\ifdefined\pdftrailerid\pdftrailerid{}\fi
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage{lmodern}
\usepackage[left=26mm,right=26mm,top=22mm,bottom=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A periodic lower bound and exact girths for the ternary Lazebnik--Ustimenko graphs},
 pdfauthor={Bernardo Quintero},
 pdfsubject={Short cycles in algebraically defined graphs},
 pdfkeywords={girth, Lazebnik--Ustimenko graphs, finite fields, icosahedral group, continuants}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\FF}{\mathbb F}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\printdoi}[1]{doi:\,\href{https://doi.org/#1}{\nolinkurl{#1}}}
\title{\bfseries A periodic lower bound and exact girths for the\\ternary Lazebnik--Ustimenko graphs}
\author{Bernardo Quintero}
\date{}
\begin{document}
\maketitle
\begin{abstract}
In more than half of all dimensions the ternary Lazebnik--Ustimenko
graph has no cycle of the shortest length allowed by the classical
girth bound. We prove this by evaluating a polynomial matrix in two
small groups. The resulting lower bound has a periodic correction
and gives the exact girth in several infinite families. We determine
all girths through dimension $179$ and find that the last exception
to equality in this range occurs at dimension $83$. We reduce equality
in every larger dimension to three existence questions about words
of signs. The lower bound, the reduction and the exact table have
formal proofs in Lean.
\end{abstract}

\section{The missing lengths}

Can $D(52,3)$ contain a cycle of length $56$ or $58$?
Both lengths satisfy the usual girth bound, and a cycle of length
$60$ is known. Hughes~\cite[Proposition~22 and Section~6]{H}
left the choice among the three open. We rule out the two shorter
lengths for different reasons. A rotation of the icosahedron would
have to have order four in the first case. A monomial of degree
$29$ would have to have derivative zero in the second.

Throughout, $G(k)$ denotes the girth of the Lazebnik--Ustimenko
graph $D(k,3)$, where $k\ge2$ counts the coordinates of a vertex.
We call the following parameter the depth of the graph.
\[
                D=\lceil k/2\rceil+2.
\]
The classical bound is $G(k)\ge 2D$~\cite{LU}.
Lazebnik and Wang ask for $G(k)$ in all dimensions
\cite[Problem~47, p.~42]{LW}. Their Table~4 and the results of
Xu, Cheng and Tang~\cite{X} show that equality can fail even in
small dimensions. Asymptotically, AFTD~\cite{Q} proved
$G(k)/k\to1$ and the author~\cite{BQ} obtained
$G(k)=k+O(\sqrt{k})$. Here we study the first few possible
lengths above $2D$.

Define $\beta(k)$ by starting at $2D$. In the applicable row of
the following table add two if the middle condition holds.
Only then, add two more if the last condition holds.
\begin{equation}\label{eq:rule}
\begin{array}{lcc}
\toprule
 &\text{First addition}&\text{Second addition}\\ \midrule
 D\ \text{odd}&3\nmid D&8\mid D+1\\
 D\ \text{even},\ k\ \text{even}&4\mid D&3\nmid D+1\\
 D\ \text{even},\ k\ \text{odd}&8\mid D&3\nmid D+1\\
\bottomrule
\end{array}
\end{equation}

\begin{theorem}\label{thm:density}
For all $k\ge2$ we have $G(k)\ge\beta(k)$ and
$\beta(k+48)=\beta(k)+48$. The improvement over $2D$
is positive in $25$ residue classes modulo $48$. In $10$ of these
classes it is four.
\end{theorem}

For instance, $D=28$ at $k=52$. The middle row applies and both
conditions hold. To see how often the bound is attained, we
combine the obstructions with explicit walks.

\begin{theorem}\label{thm:table}
Table~\ref{tab:values} gives $G(k)$ for $2\le k\le179$.
In this range $G(k)=\beta(k)$ except at
\[
       k=25,26,\quad 36\text{--}40,\quad 59\text{--}62,\quad
       81\text{--}83.
\]
\end{theorem}

In particular, $G(83)=90=\beta(83)+2$.
The bound is exact in all $96$ dimensions from $84$ to $179$.

Hughes~\cite[Proposition~22 and Theorem~23, pp.~10--11]{H} gives
the values through dimension $50$ and at $51,55,56,67,79,80,99,103,104$.
Five of his lower bounds use exhaustive computations.
Of the $120$ dimensions outside that list, $157$ and $158$ appear
in both~\cite[Table~4]{LW} and~\cite[Example~3, preprint version]{X}.
Earlier lifts~\cite[Theorems~54 and~55]{LW} also give, for example,
$115,151,152,163,175$ and $176$ from the values at $35,47,48,51,55$
and $56$. These counts describe the coverage of the table.
We verify it independently.

Does $G(k)=\beta(k)$ hold for every $k\ge84$?
Theorem~\ref{thm:families} gives an equivalent question involving
three families of polynomial identities. It suffices to find words
of signs with specified traces. Already the simplest examples
settle infinitely many dimensions without a search.

\begin{theorem}\label{thm:five}
Let $r=2\cdot3^j$ or $10\cdot3^j$, where $j\ge1$.
Then
\[
                 G(k)=2r\qquad(2r-8\le k\le2r-4).
\]
When $j$ is even, the same equality holds at $k=2r-9$.
In particular, $G(k)=60$ for $52\le k\le56$.
\end{theorem}

\begin{theorem}\label{thm:six}
For $r=9^j$ with $j\ge1$,
\[
                 G(k)=2r\qquad(2r-9\le k\le2r-4).
\]
\end{theorem}

The values at $2r-5$ and $2r-4$ already follow from
\cite[Theorems~52 and~55]{LW}. In the family $10\cdot3^j$ one
iterates the lift from $G(16)=20$. The point here is how far
the interval of equality extends to the left.

We obtain the upper bounds by repeating short words in
characteristic three. For the lower bounds the key step is to
read a cycle as two paths of the same length. At the shortest
possible length a matrix associated to one path has a monomial
trace, with a possible change of sign on one diagonal entry.
This uses the same principle as the half-turn laws in Zhang,
Cheng, Tang and Xu~\cite[Theorem~2]{Z} and
Hughes~\cite[Theorem~12 and Proposition~13]{H}.
See also the sufficient signed criterion of AFTD~\cite[Section~4]{A}.
Longer cycles allow extra terms. Following these terms as the
starting edge moves around the cycle gives the new restrictions.

Section~\ref{sec:words} translates walks into matrix products.
Section~\ref{sec:groups} proves the two obstructions to monomial
traces. Sections~\ref{sec:boundary} and~\ref{sec:two} treat the next
two lengths. Section~\ref{sec:apply} proves the girth bounds and
reduces the equality question to words. Section~\ref{sec:table}
derives the exact table. Section~\ref{sec:lean} describes the formal
proofs.

\section{From walks to half-words}\label{sec:words}

We work over $\FF_3$ throughout, extending scalars when indicated.
A word consists of signs $1,-1$. Put
\[
 H(u)=\begin{pmatrix}uX&1\\1&0\end{pmatrix},\qquad
 T(w)=H(w_1)\cdots H(w_n).
\]
Call an even word a \emph{return to precision $N$} if
$T(w)\equiv I\bmod X^N$. For $r\ge1$ we use two assertions.
\[
\begin{array}{ll}
 E(r)&\text{there is a word of length $2r$ returning to precision $r$,}\\
 B(r)&\text{there is a word of length $2r$ returning to precision $r-1$.}
\end{array}
\]

\begin{lemma}\label{lem:graph}
A cycle of length $2r$ in $D(k,3)$ gives a return of that length
to precision $D-1$. If $k$ is even or $D$ is odd, it gives
precision $D$. In the remaining case, with $k$ odd and $D$ even,
$T(w)\equiv I+\lambda X^{D-1}E_{12}\pmod{X^D}$ for some $\lambda\in\FF_3$,
where $w$ is the return word and $E_{12}$ is a matrix unit.
In all cases $r\ge D$. Conversely, a nonempty return to precision $D$
gives a cycle of at most its length.
\end{lemma}

\begin{proof}
Use the positive coordinates in~\cite[Proposition~38 and the
equations following it]{LW}. For a point $u$ and line $l$,
write $x=u_1$ and $y=l_1$. Incidence means
\[
 u_2+l_2=xy,\quad u_3+l_3=xl_2,\quad
 u_i+l_i=\begin{cases}
 y u_{i-2}& i\equiv0,1\pmod4,\\
 x l_{i-2}& i\equiv2,3\pmod4
 \end{cases}
 \quad(4\le i\le k).
\]
Extend an edge to infinitely many coordinates by the same equations
and encode it by
\[
 M=\begin{pmatrix}
 1+u_2X^2+\sum_{j\ge0}u_{4j+6}X^{2j+4} &
 yX+\sum_{j\ge0}l_{4j+4}X^{2j+3}\\
 xX+\sum_{j\ge0}u_{4j+3}X^{2j+3}&
 1+l_2X^2+\sum_{j\ge0}l_{4j+5}X^{2j+4}
 \end{pmatrix}.
\]
At a point change $y$ by $a$ and cross the new edge. This
multiplies $M$ on the right by $I+aXE_{12}$. At a line change
$x$ by $a$ and cross, multiplying by $I+aXE_{21}$. Indeed if
the columns are $P,Q$, then $P,Q-yXP$ depend only on $u$, and
$Q,P-xXQ$ only on $l$. In each case the incidence equations
determine all new coordinates. Each successive pair of changes
by $a,b$ has product $H(a)H(b)$.

Start at a point with the last edge of the cycle as incoming
edge. No change is zero. Hence after going round, $MT(w)$ and
$M$ describe the same edge. Degrees one and two record $x,y,u_2,l_2$,
which gives agreement modulo $X^3$ and settles $k=2$.
In degree $i\ge3$ the bottom and
top rows store one coordinate each with indices $2i-3$ and $2i-2$,
respectively. For example, degree three stores $u_3,l_4$.
For $k\ge3$ the indices at degree $D-1$ are $2D-5$ and $2D-4$.
Thus the matrices agree modulo $X^D$ except
possibly in the top row in degree $D-1$ when $k$ is odd.
Since $M^{-1}$ has constant term $I$, multiplying by it on
the left cannot move a top-row error of degree $D-1$ into the
bottom row before degree $D$. If $D$ is odd the possible error is
on the diagonal, since the off-diagonal entries of an even word
are odd polynomials. The identity $\det T(w)=1$ removes it.

To see $r\ge D$, write $T(w)=A B$ with $r$ letters in each
factor. The bottom rows of $A$ and $B^{-1}$ agree modulo $X^D$.
The bottom right entry of $A$ has degree at most $r-2$.
The corresponding entry of $B^{-1}$ is $(-1)^r B_{11}$,
of degree exactly $r$, as one sees by taking the degree-one
term from every factor.

Conversely, $M\bmod X^D$ determines an edge through coordinate
$k$, recovering the partners of the stored coordinates from the
incidence equations. A return therefore produces a closed walk.
When $k$ is odd and $D$ even, the same is true if
$T(w)\equiv I+\lambda X^{D-1}E_{12}\bmod X^D$. Indeed $M(0)=I$
and only the unrecorded top coordinate can change.
A shortest nonempty closed segment is a cycle because no step
immediately reverses the previous one.
\end{proof}

We first recall the half-word test. Write $A=T(u)$, where
$u$ has length $r$, and let $p=\prod u_i$. The leading term of
$A_{11}$ is $pX^r$. To obtain a pure power, we are allowed to
add or subtract the other diagonal entry.

\begin{lemma}\label{lem:pure}
For $r\ge2$, $E(r)$ holds if and only if some $u$ and
$\delta\in\{1,-1\}$ satisfy
\begin{equation}\label{eq:pure}
                   A_{11}+\delta A_{22}=pX^r.
\end{equation}
For even $r$ the sign must be $-1$.
\end{lemma}
\begin{proof}
Suppose the two halves of a return have matrices $A,B$.
Then $B-A^{-1}=A^{-1}(AB-I)$ is divisible by $X^r$. Its off-diagonal
entries have degree at most $r-1$, and the diagonal entries
have degree $r$. Hence $B=A^{-1}+X^rL$ with
$L=\operatorname{diag}(s,t)$, where $s$ is the product of
the second half and $t=-(-1)^rp$. Expanding
$\det(I+X^r A L)=1$ gives
\[
          sA_{11}+tA_{22}=-(-1)^rstX^r.
\]
Divide by $s$. This gives~\eqref{eq:pure} with $\delta=t/s$.
If $r$ is even, $A(0)=I$, so $\delta=-1$.

Conversely, take $\delta u$ as second half. For $\delta=1$ the
length $r$ is odd and $A^2=I+pX^rA$ by Cayley--Hamilton.
For $\delta=-1$ put $D_0=\operatorname{diag}(1,-1)$. Since
$H(-a)=-D_0 H(a)D_0$, the full product is
$(-1)^r(AD_0)^2=I+(-1)^rpX^rAD_0$. Both products give
the required return.
\end{proof}

\section{Two specializations}\label{sec:groups}

\begin{theorem}\label{thm:obstructions}
If $r>1$ and $E(r)$ holds, then either $r\equiv2\pmod4$
or $r$ is an odd multiple of three.
\end{theorem}

The two cases use different features of the field. In odd length,
the linear coefficient constrains the value of the matrix at $1$.
In even length, the useful point is a primitive eighth root of unity.

\subsection{The quaternion group}

Suppose $r=2m+1>1$ and~\eqref{eq:pure} holds. Put $v_i=u_i$
at odd positions and $v_i=\delta u_i$ at even positions. Set
\[
 J(a)=\begin{pmatrix}aX&-1\\1&0\end{pmatrix},\quad
 P=J(v_1)\cdots J(v_r).
\]
Then
\begin{equation}\label{eq:odd}
      \det P=1,\qquad \operatorname{tr}P=\delta^m pX^r.
\end{equation}
To verify the trace, expand the product around the cycle of
positions. An excursion from the first coordinate to the second
and back deletes an adjacent pair from the product of the
diagonal terms. The deleted pairs form a matching.

In $A_{11}+\delta A_{22}$ the matching gets weight $\delta$
if it contains $\{r,1\}$ and weight $1$ otherwise. For $P$
each deletion contributes $-1$. Each deleted pair uses one
even position except $\{r,1\}$, which uses none. With $e$ the indicator of that pair,
the even-position factor is $\delta^{m-j+e}$, absorbing the
original weight $\delta^e$. Thus the
coefficient of $X^{r-2j}$ is multiplied overall by
$(-1)^j\delta^{m-j}$, proving~\eqref{eq:odd}.

Leaving just one position uncovered gives the coefficient
$(-1)^m\sum_i v_i$ of $X$, since each choice of this position
determines the matching. Therefore $\sum_i v_i=0$.

Now put
\[
 S=\begin{pmatrix}0&-1\\1&0\end{pmatrix},\qquad
 R=\begin{pmatrix}1&1\\1&-1\end{pmatrix},\qquad
 U(z)=\begin{pmatrix}1&z\\0&1\end{pmatrix}.
\]
Since $S^2=R^2=-I$ and $RS=-SR$, the eight matrices in
$Q=\{\pm I,\pm S,\pm R,\pm SR\}$ form a quaternion group. Conjugation by $U(1)$ permutes
$S,R,SR$ cyclically. At $X=1$ the factors become $U(v_i)S$.
Moving the translations to the left puts $P(1)$ in
$U(\sum_i v_i)Q=Q$. Only $I,-I$ have nonzero trace there.
Thus $P(1)=\lambda I$ for some sign $\lambda$.

Differentiating the determinant at this scalar matrix gives
\[
   0=(\det P)'(1)=\lambda(\operatorname{tr}P)'(1)
       =\lambda\,\delta^m p\,r.
\]
It follows that $3\mid r$.

\subsection{The icosahedron}

Take $g\in\FF_9$ with $g^2+g=1$. Then $i=g^2$ satisfies
$i^2=-1$. Write $U=U(g)$ and let $\Gamma$ be the subgroup of
$\mathrm{SL}_2(\FF_9)$ generated by $S$ and $U$.

The projective image of $\Gamma$ has no element of order four.
Indeed $S^2=-I$, $U^3=I$ and $(US)^5=I$, the last identity
following from $(US)^2=gUS-I$ and $g^2+g=1$. Thus the image
is a quotient of the rotation group of the icosahedron, with
presentation
\[
                \langle s,u\mid s^2=u^3=(us)^5=1\rangle.
\]
For completeness, subdivide each face of a regular icosahedron
into six spherical triangles using the edge midpoints and face
centres. The side reflections generate the full symmetry group.
Their relations are the involutions and the circuits about the
three types of vertices, where $4,6,10$ triangles meet. These
suffice since a closed walk in the dual tiling of the sphere
contracts by face moves and backtracking. For the index-two
rotation subgroup, Reidemeister--Schreier rewriting with coset
representatives $1$ and the reflection common to the pairs of
orders two and three gives the displayed presentation. Indeed,
the products in those pairs give $s$ and $u$. The remaining pair
gives $us$ up to conjugacy and inversion. A nonidentity rotation
fixes a pair of opposite vertices, edge midpoints or face centres,
so its order is
$5,2$ or $3$. The same list of possible nontrivial orders
applies in a quotient.

For even $r$ we have $A(g)\in\Gamma$. In fact
$H(a)|_{X=g}=U(ag)S D_0$ and $D_0$ normalizes $\Gamma$,
sending $U$ to $U^{-1}$ and $S$ to $-S$. The factor $D_0$
in the diagonal difference also has a lift to $\Gamma$, given by
\[
              iD_0=(SUSU^{-1})^2 SU.
\]
Here direct multiplication uses only $g^2=1-g$.

If $4\mid r$, then $g^r=\pm1$. Lemma~\ref{lem:pure} forces
$V=A(g)iD_0$ to have trace $\pm i$. Since $\det V=1$,
\[
             \operatorname{tr}(V^2)=(\pm i)^2-2=0
             \qquad\text{in }\FF_9.
\]
Thus $V^2$ is nonscalar and $V^4=-I$. This gives a projective
element of order four, a contradiction. It completes the proof
of Theorem~\ref{thm:obstructions}.\qed

\section{One power short}\label{sec:boundary}

At full precision the two half-words differ, after inversion,
by a diagonal monomial. Losing one power permits two additional
coefficients. Following these coefficients around the word
explains which new returns become possible.

\begin{theorem}\label{thm:boundary}
Let $r\ge3$. If $r$ is odd, every return of length $2r$ to
precision $r-1$ returns to precision $r$. If $r$ is even, then
\[
              B(r)\quad\Longleftrightarrow\quad E(r)
                   \ \text{or}\ E(r/2).
\]
\end{theorem}

\begin{proof}
Index the letters cyclically from zero. Starting at $j$ let
$A_j,B_j$ be the two half-products, and $u=w_j$, $v=w_{j+r}$.
Precision is unchanged by rotation since all letters have
polynomial inverses. Degree and parity now give
\[
 L_j=\frac{B_j-A_j^{-1}}{X^{r-1}}
       =\begin{pmatrix}s_jX&b_j\\c_j&t_jX\end{pmatrix},
 \quad s_j,t_j\in\{1,-1\},\quad b_j,c_j\in\FF_3 .
\]
Indeed the diagonal entries of each half have the parity of
$r$ and its other entries have the opposite parity. The signs
are the same leading products as in Lemma~\ref{lem:pure}.
A half-turn interchanges $A_j,B_j$. Since the adjugate is
linear in dimension two,
\begin{equation}\label{eq:half}
                   L_{j+r}=-(-1)^r\operatorname{adj} L_j.
\end{equation}

For one step, $L_{j+1}=H(v)^{-1}L_j H(u)$.
Writing primes for the next coefficients, this gives
\begin{equation}\label{eq:move}
 b'=c,\quad c'=b,\quad s'=cu+t,\quad t'=s-cv,\quad su=vs'.
\end{equation}
The last equation cancels the possible term in $X^2$.
If $c=0$, then $(s',t')=(t,s)$. If $c\ne0$, then $cu$ and $t$
are signs whose sum is nonzero. Over $\FF_3$ this forces
$cu=t$, and~\eqref{eq:move} becomes
\begin{equation}\label{eq:forced}
             u=t/c,\qquad v=-s/c,\qquad (s',t')=(-t,-s).
\end{equation}

\smallskip\noindent
\emph{Odd $r$.}
After $r$ steps $b$ and $c$ have exchanged places.
Equation~\eqref{eq:half} implies $b=-c$. If either is nonzero
then both are, so~\eqref{eq:forced} holds at every step. After
$r$ steps the diagonal signs would be $(-t,-s)$, whereas
\eqref{eq:half} requires $(t,s)$. Hence $b=c=0$, which gives
precision $r$.

\smallskip\noindent
\emph{Even $r$.}
If $b=c=0$ we again have precision $r$. If both are nonzero,
two steps restore all four coefficients and every letter is
forced by~\eqref{eq:forced}. Thus $T(w)=(H(u)H(v_0))^r$
for two successive signs $u,v_0$. Write $r=3^e m$ with
$3\nmid m$. The product of the pair is $I+XN$ with $N(0)$
invertible, so its $r$th power first differs from $I$ in
degree $3^e$, with coefficient $mN(0)^{3^e}$. This degree
is at most $r/2<r-1$.

In the remaining case rotate so that $b=0$ and $c\ne0$ at
$j=0$. Two steps negate $s,t$ and restore $b,c$.
Hence~\eqref{eq:forced} gives
\[
                w_{2j}=a(-1)^j,\qquad w_{2j+1}=e_j
                \quad(0\le j<r)
\]
for a sign $a$ and signs $e_j$. This alternating pattern lets
us erase every other letter.

To see exactly how much precision survives, set
\[
 G_j=\begin{pmatrix}-(-1)^j&0\\1&-a(-1)^jX\end{pmatrix},
 \quad
 K(e;Z)=\begin{pmatrix}eZ&1\\-1&0\end{pmatrix}.
\]
Direct multiplication over $\FF_3(X)$ gives
\[
 G_jH(a(-1)^j)H(e_j)G_{j+1}^{-1}
                   =(-1)^{j+1}K(e_j;aX^2).
\]
Since $G_r=G_0$ and $K(e;Z)K(f;Z)=-H(-e)H(f)|_{X=Z}$,
the scalar signs cancel in pairs. We get
\begin{equation}\label{eq:erase}
 G_0 T(w) G_0^{-1}
             = T(-e_0,e_1,-e_2,e_3,\ldots,-e_{r-2},e_{r-1})
                    \big|_{X=aX^2}.
\end{equation}
The only term of degree $r-1$ in $T(w)-I=X^{r-1}A_0 L_0$
is in the lower left, since $A_0(0)=I$. The diagonal entries
are divisible by $X^r$ and the upper right by $X^{r+1}$ by
parity. Conjugating first by $\operatorname{diag}(1,X)$
therefore makes every entry divisible by $X^r$. Indeed
$G_0=\left(\begin{smallmatrix}-1&0\\1&-a\end{smallmatrix}\right)
\operatorname{diag}(1,X)$, and the remaining constant conjugation
preserves divisibility. The word
on the right of~\eqref{eq:erase} thus gives $E(r/2)$.

Conversely, given a word witnessing $E(r/2)$, choose the signs
$e_j$ to put that word on the right of~\eqref{eq:erase} and
take $a=1$. Substitution doubles the precision to $r$.
Conjugating back loses at most one power of $X$, proving
$B(r)$. Finally, $E(r)$ implies $B(r)$ by definition.
\end{proof}

When $r$ is twice an odd number the extra alternative in
Theorem~\ref{thm:boundary} adds no new half-lengths. The
conjugation back in~\eqref{eq:erase} can be made lossless.
For $m\ge3$ the following implication is the ternary case of
Xu, Cheng and Tang~\cite[Theorem~2(3), preprint version]{X}
with $m=2w+1$. See also the matrix lift in
Hughes~\cite[Proposition~15]{H}. We give a proof in the present notation.

\begin{lemma}\label{lem:double}
If $m$ is odd and $E(m)$ holds, then $E(2m)$ holds.
\end{lemma}
\begin{proof}
First choose a word $v$ of length $m$ with
$\operatorname{tr}T(v)=cX^m$ for a sign $c$. For $m=1$ use
$v=(1)$. Otherwise take a solution of~\eqref{eq:pure} and
multiply the letters in even positions by $\delta$.
The matching calculation for~\eqref{eq:odd}, now with $H$
in place of $J$, multiplies the coefficient of $X^{m-2j}$
by $\delta^{(m-1)/2-j}$. Thus the ordinary trace is a monomial.

The identity~\eqref{eq:erase} is a matrix multiplication valid for
every even $r\ge2$, including $r=2$. Take $r=2m$ and $a=1$, with
$(v,v)$ on the right. By Cayley--Hamilton its product after substitution
is $I+Q$, where $Q=cX^{2m}T(v)|_{X=X^2}$. The possible loss
of one power occurs only in the lower left entry of $G_0^{-1}QG_0$.
This entry is
\[
              (Q_{11}-Q_{12}+Q_{21}-Q_{22})/X .
\]
Its numerator vanishes through degree $2m$, since the coefficient
of the lowest-degree term of the error is $c\left(\begin{smallmatrix}
0&1\\1&0\end{smallmatrix}\right)$. Hence the resulting word of
length $4m$ returns to precision $2m$.
\end{proof}

\section{Two powers short}\label{sec:two}

The last step in the periodicity question needs one more coefficient.
We will also use it to recover the coordinate missing in odd dimension.
For a word $u$ of length $r$ write $A=T(u)$. Let $P(r,n)$ mean
that for some such word and some sign $\delta$,
\[
 X^n\mid A_{11}+\delta A_{22},\qquad
 \delta=-1\ \text{if $r$ is even}.
\]
Thus $P(r,r)$ is equivalent to $E(r)$ for $r\ge2$ by
Lemma~\ref{lem:pure}. The same two constructions in that proof
turn $P(r,n)$ into a return of length $2r$ to precision $n$.

\begin{theorem}\label{thm:two}
For $r\ge5$ a return of length $2r$ to precision $r-2$ exists
if and only if
\[
 P(r,r-2)\quad\text{or}\quad \bigl(r\equiv4\pmod8\ \text{and }E(r/2)\bigr).
\]
\end{theorem}

For odd $r$ this is simply the criterion $P(r,r-2)$.
The key observation is that at some rotation one of the
off-diagonal entries of the error matrix vanishes. This makes its
determinant split and allows a second use of the quaternion group.

\begin{proof}
The reverse implication follows from the preceding construction
and Theorem~\ref{thm:boundary}. For necessity, first suppose we
have precision at least $r-1$. That theorem gives $E(r)$ or,
for even $r$, $E(r/2)$. In the latter case either $r/2$ is odd
and Lemma~\ref{lem:double} gives $E(r)$, or
Theorem~\ref{thm:obstructions} forces $r/2\equiv2\pmod4$.

It remains to consider exact precision $r-2$. Use the cyclic half-products of
Section~\ref{sec:boundary}, with
\[
 L_j=\frac{B_j-A_j^{-1}}{X^{r-2}}
    =\begin{pmatrix}s_jX^2+a_j&b_jX\\c_jX&t_jX^2+d_j\end{pmatrix}.
\]
As before, $s_j,t_j$ are signs and the other coefficients lie in
$\FF_3$. The constant matrix is nonzero at every rotation, since
$A_jB_j-I=X^{r-2}A_jL_j$ and precision is rotation invariant.

The half-turn identity~\eqref{eq:half} is unchanged.
Writing $u,v$ for the first signs of the two halves, the identity
$L_{j+1}=H(v)^{-1}L_jH(u)$ gives
\[
 a'=d,\quad d'=a,\quad b'=c,\quad c'=b+au-dv,\quad
 s'=cu+t,\quad t'=s-cv,\quad su=vs'.
\]
Thus whenever $c\ne0$, the forced signs in~\eqref{eq:forced}
still apply.

Suppose $c_j\ne0$ at every step. For odd $r$ the diagonal signs
after $r$ steps would be $(-t,-s)$ instead of $(t,s)$.
For even $r$ the same calculation gives $(s,t)$, whereas the
half-turn gives $(-t,-s)$. Hence $s=-t$ at every step, so
$u=v$ by~\eqref{eq:forced}. The halves coincide. Writing
$A=A_0$, we have $X^{r-2}\mid A^2-I$ entrywise, and $A+I$
is invertible modulo $X^{r-2}$ since $A(0)=I$. This gives
a return of length $r$ to precision $r-2>r/2$, impossible by
the half-degree argument of Lemma~\ref{lem:graph}.

Choose a rotation with $c=0$ and omit its subscript. Since
$a,d$ are not both zero,
\[
             \det L=(sX^2+a)(tX^2+d)
\]
has a root $\xi$ with $\xi^2=\sigma\in\{1,-1\}$ in an
extension of $\FF_3$. The matrix $A(\xi)B(\xi)$ has determinant
one, and $A(\xi)B(\xi)-I$ is singular. Its trace before subtracting
$I$ is therefore $2$.

In fact $A(\xi)B(\xi)=I$. To see this, the coefficients of $X$
in the off-diagonal entries of the polynomial product $AB$ vanish
since $r-2\ge2$. Thus the sums of the letters at odd and at even
positions vanish
separately. For any consecutive pair $e,f$ the substitution
$X=\xi$ gives
\[
 H(e)H(f)\big|_{X=\xi}
 =C_\xi\bigl(-J(e)J(-\sigma f)\big|_{X=1}\bigr)C_\xi^{-1},
 \qquad C_\xi=\operatorname{diag}(\xi,1).
\]
The new list of arguments of $J$ still has sum zero, and the
scalar $(-1)^r I$ belongs to $Q$. As in
Section~\ref{sec:groups}, the product inside the conjugation
belongs to $Q$, whose only element of trace $2$ is $I$.

It follows that $L(\xi)=0$. In particular
\[
 b=c=0,\qquad L=(X^2-\sigma)\operatorname{diag}(s,t).
\]
Expanding $\det(I+X^{r-2}AL)=1$ and cancelling the common factor
gives
\[
 sA_{11}+tA_{22}=-(-1)^rst X^{r-2}(X^2-\sigma).
\]
For even $r$ the constant term forces $t=-s$. In either parity
we obtain $P(r,r-2)$.
\end{proof}

\begin{lemma}\label{lem:ragged}
Let $r\ge5$ be odd. If a word of length $2r$ returns to precision
$r-2$ and the lower left entry of its product has zero coefficient
of degree $r-2$, then it returns to precision $r$.
\end{lemma}
\begin{proof}
At exact precision $r-2$ the preceding proof gives $ad\ne0$
at one rotation and hence at every rotation, since $a'=d,d'=a$.
But $A_0(0)$ exchanges the two rows, so both off-diagonal
entries of $A_0B_0$ have nonzero coefficient of degree $r-2$.
This excludes exact precision $r-2$. Now apply
Theorem~\ref{thm:boundary}.
\end{proof}

\section{Consequences for girth}\label{sec:apply}

Here is an exact version of the tests. Define $M(D,k)$ to
mean $E(D)$, with the additional alternative $E(D/2)$ allowed
when $D$ is even and $k$ is odd.

\begin{corollary}\label{cor:rule}
We have $G(k)=2D$ precisely when $M(D,k)$ holds. If it fails,
then $G(k)=2D+2$ precisely when $B(D+1)$ holds.
\end{corollary}
\begin{proof}
At the first length, Lemma~\ref{lem:graph} and
Theorem~\ref{thm:boundary} give necessity. For sufficiency only
the extra alternative needs discussion. Use the reverse
construction in~\eqref{eq:erase}. Its only possible error in
degree $D-1$ is in the lower left, as conjugating back divides
that entry by $X$. A one-letter rotation moves the error to
the upper right because $H(a)$ at zero exchanges the two
coordinates. That entry is exactly the missing coordinate, so
the walk closes.

At the second length, $B(D+1)$ always suffices. For necessity
only $k$ odd and $D$ even need attention. In this case apply
Lemma~\ref{lem:ragged} to the word supplied by the proof of
Lemma~\ref{lem:graph}, with $r=D+1$.
\end{proof}

For instance, for every $j\ge1$,
\[
          G(8j+3)=8j+8\quad\Longleftrightarrow\quad
          G(4j)=4j+4.
\]
Indeed $D=4j+4$ cannot satisfy $E(D)$. The other alternative
is $E(2j+2)$, precisely the condition on the right. The
right-to-left implication is a special case of Xu, Cheng and
Tang~\cite{X}, recorded in~\cite[Theorem~54(ii)]{LW}.
The obstruction supplies the converse over $\FF_3$.

We now apply the arithmetic obstructions to the two columns
of~\eqref{eq:rule}.

\begin{proof}[Proof of Theorem~\ref{thm:density}]
For odd $D$, Corollary~\ref{cor:rule} requires $E(D)$ at
the first length. At the next length it requires $B(D+1)$ if
the first length is absent. Whenever $8\mid n$, both $E(n)$
and $E(n/2)$ fail by Theorem~\ref{thm:obstructions}. Thus
$B(n)$ fails by Theorem~\ref{thm:boundary}, proving the first
row.

For even $D$, the first length needs $E(D)$ if $k$ is even
and $B(D)$ if $k$ is odd. At the second length $B(D+1)$
is equivalent to $E(D+1)$, which requires $3\mid D+1$.

For every $D\ge3$ there are two dimensions $2D-5,2D-4$, except
that we omit $k=1$. As $D$ varies modulo $24$, the three rows
therefore give $16+6+3=25$ classes modulo $48$ for the first
improvement and $4+4+2=10$ for the second. Increasing $k$ by
$48$ increases $D$ by $24$ and leaves every test unchanged.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:five}]
For $k=2r-8$ we have $D=r-2$ divisible by four and
$3\nmid D+1$. Thus the second row gives $G(k)\ge2r$.
For $k=2r-9$ and even $j$, we have $r\equiv2\pmod8$, so
the third row gives the same bound.

Girth is nondecreasing in $k$. Indeed projection to fewer
coordinates preserves the labels that distinguish neighbours,
so a cycle projects to a closed walk without backtracking.

It remains to give a return at $D=r$. For $r_0=2$ use
$u=(1,1)$ in Lemma~\ref{lem:pure}. For $r_0=10$ take
\[
              u=(+,+,-,-,+,-,+,+,-,-).
\]
Direct multiplication gives $A_{22}=1+X^2+X^8$ and
$A_{11}=A_{22}-X^{10}$. In each case $w=(u,-u)$ returns to
precision $r_0$. Repeating it $3^j$ times gives the claim,
since
\[
             T(w)^{3^j}-I=(T(w)-I)^{3^j}.
\]
For dimension $52$ this is the word of length $20$ repeated
three times. The $56$-cycle would contradict the icosahedral
test at $r=28$. A $58$-cycle would improve to precision $29$
and contradict the quaternion test.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:six}]
At $k=2r-9$ we have $D=r-2$ odd, $3\nmid D$ and $8\mid D+1$.
The first row gives the lower bound. The word consisting of
$2r$ copies of $1$ returns to precision $r$, since
$H(1)^2=I+XH(1)$ and $r$ is a power of three. Apply
Lemma~\ref{lem:graph} and monotonicity.
\end{proof}

\subsection{What would settle all larger dimensions?}

The regularity visible in the table has an exact formulation.
Recall that $P(r,n)$ asks for a signed diagonal sum divisible by
$X^n$ in a product of $r$ letters, with a minus sign for even $r$.

\begin{theorem}\label{thm:families}
The assertion $G(k)=\beta(k)$ for every $k\ge84$ is equivalent
to the conjunction of the following three statements.
\begin{align*}
 P(r,r)   &\quad\text{for all }r\ge26\text{ with }r\equiv2\pmod4,\\
 P(r,r)   &\quad\text{for all odd }r\ge45\text{ divisible by three},\\
 P(r,r-2) &\quad\text{for all }r\ge49\text{ with }r\equiv1\pmod{24}.
\end{align*}
\end{theorem}

\begin{proof}
Assume first that the equality holds. For $r$ in the first family
take $k=4r-5$. Then $D=2r\equiv4\pmod8$ and $\beta(k)=2D$.
Since $E(2r)$ is impossible, Corollary~\ref{cor:rule} forces
$E(r)$. For the second family take $k=2r-4$. Now $D=r$ and
$\beta(k)=2D$, so again $E(r)$ is necessary. In both cases
Lemma~\ref{lem:pure} gives $P(r,r)$.

For the third family take $k=2r-8$. Then $D=r-2$ is odd,
$3\nmid D$ and $8\mid D+1$. Hence $\beta(k)=2r$. Since
$k$ is even, a cycle of this length gives a return to precision
$r-2$. Theorem~\ref{thm:two} gives $P(r,r-2)$.

Conversely, fix $k\ge84$, so $D\ge44$. We supply a walk at
each prescribed length in~\eqref{eq:rule}.

\smallskip\noindent
\emph{No addition.}
If $D$ is odd it is a multiple of three, and the second family
gives $E(D)$. If $D\equiv2\pmod4$ use the first family for $E(D)$.
Otherwise $k$ is odd and $D\equiv4\pmod8$. Here $D=44$ would force
$k=83$, so $D\ge52$. The first family gives $E(D/2)$, as
required by Corollary~\ref{cor:rule}.

\smallskip\noindent
\emph{One addition.}
Put $r=D+1\ge45$. Either $r$ is an odd multiple of three, or
$r$ is even with $8\nmid r$. For $r\equiv4\pmod8$ we have
$r\ge52$, so the first family gives $E(r/2)$. In all other cases
we have $E(r)$. Thus $B(r)$ holds.

\smallskip\noindent
\emph{Two additions.}
Put $r=D+2$. For even $D$ we have $4\mid D$ and hence $E(r)$
by the first family. For odd $D$ we have $8\mid D+1$ and
$3\nmid D$. Thus $r\equiv1\pmod8$ and $r\not\equiv2\pmod3$.
If $3\mid r$ use the second family. Otherwise $r\equiv1\pmod{24}$
and $r\ge49$, so the third family supplies the needed precision
$r-2=D$. This completes the proof.
\end{proof}

For $r=2m$ with $m$ an odd multiple of three and $m\ge45$,
Lemma~\ref{lem:double} recovers the first condition from the
second. The third condition concerns a different kind of word.
The monomial trace is impossible there, and one must allow the
term of degree $r-2$.

\section{The exact girths}\label{sec:table}

\begin{table}[ht]
\centering
\caption{The girth of $D(k,3)$. Read down each pair of columns.
Both endpoints of each interval are included.}\label{tab:values}
\begin{tabular}{lr@{\hspace{13mm}}lr@{\hspace{13mm}}lr}
\toprule
$k$ & $G(k)$ & $k$ & $G(k)$ & $k$ & $G(k)$\\ \midrule
2 & 6 & 59--64 & 68 & 123--128 & 132 \\
3 & 8 & 65--67 & 72 & 129--131 & 136 \\
4--8 & 12 & 68--72 & 76 & 132--134 & 138 \\
9--14 & 18 & 73--74 & 78 & 135--136 & 140 \\
15--16 & 20 & 75--80 & 84 & 137--138 & 146 \\
17--19 & 24 & 81--86 & 90 & 139--144 & 148 \\
20--24 & 28 & 87--88 & 92 & 145--146 & 150 \\
25--26 & 34 & 89--90 & 98 & 147 & 152 \\
27--32 & 36 & 91--96 & 100 & 148--152 & 156 \\
33--35 & 40 & 97--98 & 102 & 153--158 & 162 \\
36--39 & 48 & 99 & 104 & 159--160 & 164 \\
40--42 & 50 & 100--104 & 108 & 161--163 & 168 \\
43--48 & 52 & 105--110 & 114 & 164--168 & 172 \\
49--50 & 54 & 111--112 & 116 & 169--170 & 174 \\
51 & 56 & 113--115 & 120 & 171--176 & 180 \\
52--56 & 60 & 116--120 & 124 & 177--179 & 184 \\
57--58 & 66 & 121--122 & 126 &  &  \\
\bottomrule
\end{tabular}
\end{table}

We prove Theorem~\ref{thm:table} by checking just the endpoints
of each interval. Monotonicity reduces the upper bound to the
right endpoint and the lower bound to the left. We give the
finite checks explicitly so that they can be repeated without
the proof assistant.

\subsection{Upper bounds}

Write $b$ for a right endpoint and $2r$ for the proposed girth.
The files \texttt{search/tight.json} and \texttt{search/derived.json}
give the signs for full returns. For $r=2,3$ we can take the words
$(1,1,-1,-1)$ and $(1,1,1,1,1,1)$ respectively. Whenever we
have $E(r)$, Lemma~\ref{lem:graph} suffices since the depth at
$b$ is at most $r$. For example, the half-word of length $87$
has ordinary trace $-X^{87}$ and gives the interval $169$--$170$.
For $171\le k\le176$ we need $E(90)$. The word giving $E(30)$
in the proof of Theorem~\ref{thm:five} has length $60$.
Tripling it gives $E(90)$.

At $b=26,42,58,90,138$ a full return is unnecessary.
Here $D=r-2$ and the file \texttt{search/two.json} gives
$P(r,r-2)$ at $r=17,25,33,49,73$, respectively. For instance,
at $r=73$ the ordinary trace is $-X^{73}-X^{71}$. Repeating
that half-word closes a walk in dimension $138$.

All remaining endpoints are odd. Except at $b=39$ we have
$D=r$ even and a full return of half-length $r/2$.
Apply Corollary~\ref{cor:rule}. In particular, $E(46)$ gives
a walk of length $184$ at $b=179$. At $b=39$ use
\eqref{eq:erase} backwards twice. Start with $E(6)$ and double
the length from $12$ to $24$, obtaining precision at least $11$.
Doubling again gives length $48$ and precision at least $21$.
In degree $21$ only the lower left entry can be in error.
Rotate once to put this error in the unrecorded coordinate at
depth $22$, as in Corollary~\ref{cor:rule}.

\subsection{Lower bounds}

The bound $\beta(k)$ suffices at every left endpoint except
$25,36,40,59,81$. We use six small exclusions. All the
statements in the following display are false.
\begin{equation}\label{eq:exclude}
 \begin{gathered}
 P(15,15),\qquad P(21,21),\qquad P(33,33),\\
 P(22,20),\qquad P(23,21),\qquad P(24,22).
 \end{gathered}
\end{equation}
The first row rules out $E(15)$, $E(21)$ and $E(33)$ by
Lemma~\ref{lem:pure}. Also $E(22)$ fails, since $P(22,22)$ would imply
$P(22,20)$.

We explain the computation of~\eqref{eq:exclude}. For odd $r$
the change of signs in Lemma~\ref{lem:double} preserves the
vanishing of each coefficient individually, so we need only
test the ordinary trace. For even $r$ we test the diagonal
difference. Negating all letters allows us to start with $1$.
Start with $(a,b,c,d)=(1,0,0,1)$ and for each sign $u$ replace
the entries, in row order, by
\[
                  (uXa+b,\ a,\ uXc+d,\ c).
\]
At length $r$ check the coefficients below degree $n$ in
$a+(-1)^{r+1}d$.

At $r=33$ we shorten the computation by taking the least
rotation, also allowing simultaneous negation, with $1$ ordered
before $-1$. Each suffix of its first eleven letters must be
at least the prefix of the same length, and so must the negation
of that suffix. Otherwise rotating to its start improves the
word while preserving the trace condition. This leaves $210$
prefixes and $210\cdot2^{22}$ completions to test. None passes.
The program \texttt{checks/exclusions.cpp} performs the six
checks and the additional calculation below.

We apply Corollary~\ref{cor:rule} at the five endpoints.
\begin{itemize}
\item At $k=25$ we have $D=15$. Both $E(15)$ and $B(16)$
fail, the latter since $8\mid16$. This gives $G(25)\ge34$.
\item At $k=59$ the first length fails since $8\mid32$.
The second would give $E(33)$, so $G(59)\ge68$.
\item At $k=81$ we have $D=43$. The first length fails
since $3\nmid43$. The second requires $E(44)$ or $E(22)$.
Both fail, giving $G(81)\ge90$.
\item At $k=40$ the first two lengths require $E(22)$ and
$E(23)$ respectively. Length $48$ would give precision $22$,
contradicting Theorem~\ref{thm:two} and~\eqref{eq:exclude}.
Thus $G(40)\ge50$.
\item At $k=36$ the first two lengths require $E(20)$ and
$E(21)$ respectively. Theorem~\ref{thm:two} and~\eqref{eq:exclude}
exclude length $44$ at precision $20$ and length $46$ at
precision $21$. Only length $46$ at exact precision $20$ remains.
\end{itemize}

\subsection{The remaining length in dimension 36}

For an exact return to precision $20$ with halves of length
$23$, write
\[
 L=\frac{B-A^{-1}}{X^{20}}=
 \begin{pmatrix}sX^3+aX&bX^2+c\\dX^2+e&tX^3+fX\end{pmatrix}.
\]
As before $s,t$ are signs. Expanding $\det(I+X^{20}AL)=1$
gives $\operatorname{tr}(AL)=X^{20}\det L$.
At zero, $A$ interchanges the two rows, so $c+e=0$.
Exactness implies $c\ne0$. There are therefore only
$2^3\cdot3^4=648$ possible initial matrices.

For each initial matrix $L_0$, start at $L=L_0$.
For each pair of signs $u,v$ form
\[
                     L'=H(v)^{-1}L H(u).
\]
Retain the step only when $L'$ has the same form and sign
conditions. Equivalently, in the order $s,t,c,a,f,b,d$, its entries
are
\[
         (t+du,\ s-vd,\ -c,\ f-cu,\ a+vc,\ d,\ b+au-v(f-cu)),
\]
where the first two must be nonzero and $su=v(t+du)$ cancels
the term of degree four. After $23$ steps require
$L=\operatorname{adj} L_0$ by~\eqref{eq:half}.

The resulting $1\,009\,424$ paths include every possible
return under consideration. For each path concatenate its
$23$ first signs $u$ with its $23$ second signs $v$. Direct
multiplication gives no product congruent to $I$ modulo $X^{20}$.
Thus $G(36)\ge48$. This completes the proof of
Theorem~\ref{thm:table}.

\section{Formal proofs and data}\label{sec:lean}

The Lean 4.34.1 project starts from the incidence equations.
The file \path{Ternary/Model/Graph.lean} defines incidence on
two copies of the space of $k$ coordinates over $\mathbb Z/3\mathbb Z$.
The conclusions use the girth of a simple graph in Mathlib.
The following declarations are in the namespace \texttt{Ternary.Rigid}.
\begin{center}
\small
\begin{tabular}{ll}
\toprule
Result & Principal declarations\\ \midrule
Theorem~\ref{thm:density}&\texttt{envelope\_lower}, \texttt{envelope\_period},
\texttt{strict\_classes}, \texttt{four\_classes}\\
Theorem~\ref{thm:table}&\texttt{exact\_2\_179}, \texttt{sharp\_84\_179}, \texttt{exceptional\_83}\\
Theorems~\ref{thm:five} and~\ref{thm:six}&\texttt{five\_dimensions}, \texttt{d52\_exact}, \texttt{six\_dimensions}\\
Theorem~\ref{thm:two}&\texttt{odd\_two\_iff}, \texttt{two\_iff}\\
Corollary~\ref{cor:rule}&\texttt{girth\_first}, \texttt{girth\_second}\\
Theorem~\ref{thm:families}&\texttt{envelope\_iff}\\
\bottomrule
\end{tabular}
\end{center}

The formal and written proofs sometimes take different routes.
For the even obstruction Lean verifies that a list of $120$
matrices contains the identity, is closed under right multiplication
by each evaluated pair of letters, and has no diagonal difference
equal to $1$ or $-1$. This suffices by induction on the word length.
For Theorem~\ref{thm:two} Lean treats odd and even half-lengths
separately in \texttt{OddTwo} and \texttt{RootTwo}. In the even
case the proof in \texttt{Quarter} excludes one configuration by
showing that it would force the two half-words to be identical.
For $P(33,33)$ Lean uses $108$ prefixes of length $11$.
A fixed table of ten-bit scores ranks the first ten signs of
each prefix. The proof in \texttt{Cover.lean} checks that some
rotation and choice of overall sign survives this selection.
It then suffices to test the completions, as with the $210$
lexicographic prefixes of the separate C++ check. At dimension
$36$ Lean uses additional restrictions on the determinant of $L$
to shorten the finite calculation.

The proof of the table includes every finite exclusion. The
Python and C++ checks supply independent tests, and none of their
outputs is assumed in Lean. The separate note \texttt{SEARCH.md}
explains how to discover the longer words. The verification directory
contains the theorem statements, an export of the proofs and
instructions for replay.

\paragraph{Disclosure.}
The author used AI in the research, Lean formalization, verification and writing of this work.

\end{document}